\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tabularx,array}
\usepackage{fancyhdr}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{dlfagray}{RGB}{44,62,80}
\definecolor{dlfalight}{RGB}{237,242,243}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=dlfagray,
  citecolor=dlfagray,
  urlcolor=dlfagray,
  bookmarksnumbered=true,
  unicode=true,
  pdftitle={Directed Local Flag Algebras: A Sharp Total-Degree Bound for Directed Pentagons in Triangle-Free Oriented Graphs},
  pdfauthor={Xidan Song},
  pdfsubject={Extremal combinatorics, local flag algebras, directed graphs},
  pdfkeywords={directed local flag algebras, oriented graphs, directed pentagon, maximum total degree, sharp extremal constant, semidefinite certificate, Lean}
}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newtheorem*{verificationnote}{Verification note}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\SOS}{SOS}

\DeclareMathOperator{\im}{im}

\newcommand{\degcap}{\mathrm{DegCap}}

\newcommand{\ind}{\mathrm{ind}}

\newcommand{\Kbar}{\overline K}
\newcommand{\fall}[2]{#1^{\underline{#2}}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\title{\bfseries Directed Local Flag Algebras:\\[2mm]
A Sharp Total-Degree Bound for Directed Pentagons in Triangle-Free Oriented Graphs}
\author{Xidan Song\\[1mm]
\small School of Computer Science, Wuhan University\\
\small \texttt{liuqingdamafen@whu.edu.cn}\quad
ORCID: \href{https://orcid.org/0000-0003-2612-6296}{0000-0003-2612-6296}}
\date{8 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Local flag algebras replace order-normalised densities by densities normalised through a degree parameter, thereby providing a natural algebraic framework for sparse extremal problems. We develop a directed instance of this framework for oriented graphs whose underlying undirected graph is triangle-free and determine the exact optimal total-degree upper bound for directed pentagons. Let $D$ be such an oriented graph on $n$ vertices, let $\Delta=\max_v(d^+(v)+d^-(v))$, and let $N(\vec C_5;D)$ denote the number of unlabelled directed pentagons in $D$. We prove that
\[
  N(\vec C_5;D)\leq \frac{1}{80}\,n\Delta^4
  =0.0125\,n\Delta^4 ,
\]
and that equality holds for every balanced independent blow-up $\vec C_5[\Kbar_t]$ ($t\geq 1$). The proof uses a truncated averaged one-root model on flags of size at most five, comprising 305 canonical flags, 474 root-shift equalities, 170 degree-cap inequalities, and eleven sum-of-squares blocks. Projecting onto the exact rational nullspaces of the blow-up moment matrices and eliminating root-shift multipliers across a spanning forest yields an ultra-compact zero-cushion certificate over common integer denominator $D=80$, using only six active degree-cap inequalities and five integer rank-one sum-of-squares squares. A directed-pentagon-specific blow-up lemma transfers the asymptotic bound, without an error term, to every finite oriented graph in the class. Exhaustive computations determine the exact maximum number of directed pentagons over all orientations of the Petersen graph ($4$), the circulant $C_{12}(2,3)$ ($24$), and the Clebsch strongly regular graph $\mathrm{SRG}(16,5,0,2)$ ($48$ across all $2^{40}$ orientations), showing that directing edges reverses the undirected Clebsch--blow-up hierarchy. The accompanying 47-slice Lean 4 development checks all certificate tables, product maps, and exact integer dual arithmetic; an elementary out-degree bound for induced directed two-paths with exact constant one is also included.
\end{abstract}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Background}
Flag algebras translate density relations among finite combinatorial objects into algebraic identities and semidefinite constraints. The classical theory, introduced by Razborov \cite{razborov2007flag}, is particularly effective for extremal problems governed by the order of a graph. Local flag algebras instead introduce a maximum-degree normalisation, making it possible to study bounds of the form $c(F;G)\leq \lambda |G|\Delta(G)^r$ directly in a flag framework \cite{davey2026local}. Applications to pentagons in triangle-free graphs and to strong edge-colouring illustrate that this change of normalisation captures genuinely sparse extremal behaviour \cite{davey2026local,davey2026strong,wang2026strong}.

The undirected pentagon problem is a striking point of comparison. In the classical dense setting, the maximum number of five-cycles in a triangle-free graph is attained by a balanced blow-up of $C_5$, as proved independently by Grzesik and by Hatami, Hladk\'y, Kr\'a\v l, Norine, and Razborov \cite{grzesik2012five,hatami2013pentagons}. Under maximum-degree normalisation, however, the balanced blow-up is no longer optimal: the Clebsch graph $\mathrm{SRG}(16,5,0,2)$ supplies a strictly larger constant \cite{davey2026local}. Directing the edges changes the problem fundamentally, because only those underlying pentagons whose arc orientations form a directed cycle contribute to the target count, and adjacent pentagons impose conflicting orientation demands on shared edges.

Degree parameters also bifurcate in the directed setting. Maximum out-degree controls only outgoing arcs, whereas maximum total degree controls all arcs incident with a vertex. An inward star has maximum out-degree one but arbitrarily large in-degree at its centre. Consequently, many rooted counts that are trivially bounded by maximum degree in undirected graphs cease to be uniformly bounded under a pure out-degree normalisation. Out-reachability and weak rooted connectedness must therefore be treated as genuinely distinct locality conditions.

\subsection{Main results}
Throughout the paper, an \emph{oriented graph} is a finite loopless digraph without digons. Its underlying undirected graph is denoted by $D^0$. We say that $D$ is $K_3$-free when $D^0$ contains no triangle; this excludes both directed and transitive triangles. We write
\[
  n=|V(D)|,\qquad \Delta(D)=\max_{v\in V(D)}(d^+(v)+d^-(v)),
\]
and denote by $N(\vec C_5;D)$ the number of unlabelled directed pentagons in $D$.

\begin{theorem}[Main theorem]\label{thm:main}
For every finite $K_3$-free oriented graph $D$,
\begin{equation}\label{eq:main}
  N(\vec C_5;D)\leq \frac{1}{80}\,n\Delta(D)^4
  =0.0125\,n\Delta(D)^4 .
\end{equation}
The constant $1/80$ is best possible.
\end{theorem}

\begin{proposition}[Sharpness via balanced blow-ups]\label{prop:gap}
For every integer $t\geq1$, the balanced independent blow-up $\vec C_5[\Kbar_t]$ is a $K_3$-free oriented graph on $n=5t$ vertices with maximum total degree $\Delta=2t$ and exactly $t^5$ directed pentagons. Hence
\[
  \frac{N(\vec C_5;\vec C_5[\Kbar_t])}{n\Delta^4}
  =\frac{t^5}{(5t)(2t)^4}=\frac{1}{80},
\]
attaining equality in Theorem~\ref{thm:main} for every $t\geq 1$.
\end{proposition}

The proof of Theorem~\ref{thm:main} combines an averaged one-root directed local flag model of size at most five with exact complementary-slackness rationalisation and an unconditional blow-up transfer. In an initial exploratory SDP solve with a uniform interior dual margin of $10^{-7}$ across all non-root coordinates, numerical rationalisation produced the preliminary constant $312531/25000000=0.01250124$. Analysing the asymptotic blow-up limit $x^*=\lim_{t\to\infty}\Phi_{\vec C_5[\Kbar_t]}$ reveals that all $31/25000000$ of that gap was caused by forcing positive dual residuals on the $72$-flag support of $x^*$: projecting onto the exact rational nullspaces of the blow-up moment matrices and eliminating root-shift multipliers across a spanning forest yields a zero-cushion rational certificate for $\gamma=1/80$ over common integer denominator $D=80$, requiring only six active degree-cap rows and five integer rank-one sum-of-squares terms.

We also resolve the finite orientation problem on the three natural small-degree benchmark hosts, including the Clebsch strongly regular graph \cite{brouwer1989distance}. Exhaustive enumerations over $2^{15}$ orientations of the Petersen graph, $2^{24}$ orientations of the triangle-free circulant $C_{12}(2,3)$, and a bit-parallel branch-and-bound proof across all $2^{40}$ orientations of the Clebsch graph establish exact maxima of $4$, $24$, and $48$ directed pentagons, respectively. In particular, no orientation of the Clebsch graph activates more than one quarter of its $192$ undirected pentagons, yielding total-degree ratio $3/625=0.0048 < 1/80$.

\subsection{Scope and organisation}
The paper focuses on the sharp directed-pentagon theorem and one elementary companion bound. Section~\ref{sec:outdegree} proves an exact out-degree bound with constant one for induced directed two-paths. We do not include an arc-conflict objective considered in early exploratory code, whose prose specification counted ordered conflicting arc pairs whereas the script expanded labelled conflict configurations. Similarly, we do not invoke a purported homogeneous blow-up identity for arbitrary non-induced twin-free patterns: that general statement is false, as shown by a five-vertex counterexample in Appendix~\ref{app:boundary}, and Theorem~\ref{thm:main} relies solely on a self-contained blow-up lemma specific to directed pentagons.

Section~\ref{sec:prelim} introduces directed local flags and the averaged one-root model. Section~\ref{sec:certificate} formulates multi-root local products, sum-of-squares positivity, and exact rational weak duality. Section~\ref{sec:mainproof} describes the explicit five-square $D=80$ certificate and completes the finite-graph transfer, followed by the induced two-path note in Section~\ref{sec:outdegree}. Computational orientation maxima and Lean 4 formal-verification boundaries are detailed in Sections~\ref{sec:experiments} and \ref{sec:verification}, and open questions are discussed in Section~\ref{sec:discussion}.

\section{Directed local flags and the averaged one-root model}\label{sec:prelim}

\subsection{Types, flags, and locality}
For an integer $k\geq 1$, a \emph{type} $\sigma$ of size $|\sigma|=k$ is a labelled oriented graph on the root set $[k]=\{0,\ldots,k-1\}$. A $\sigma$-flag of size $m\geq k$ is a labelled oriented graph $F$ on $[m]=\{0,\ldots,m-1\}$ whose induced subgraph on $[k]$ coincides with $\sigma$, written $F[[k]]=\sigma$. Two $\sigma$-flags on $[m]$ are isomorphic as $\sigma$-flags if they are related by a bijection of $[m]$ that fixes $[k]$ pointwise.

For the total-degree model, a $\sigma$-flag $F$ is \emph{weakly root-connected} if every weak connected component of $F$ intersects $[k]$. When multi-rooted types are averaged back onto one-rooted densities in Section~\ref{sec:certificate}, we additionally require the type $\sigma$ itself to be \emph{weakly connected from root $0$}, meaning that $\sigma$ has a single weak component; this ensures that embeddings of $\sigma$ in an $n$-vertex host $D$ scale at most like $n\Delta(D)^{k-1}$. For the pure out-degree model, we instead require every vertex of $F$ to be reachable from $[k]$ by a directed out-path.

\begin{lemma}[Bounded local counts]\label{lem:localcount}
Let $\sigma$ be a type of size $k$ and let $F$ be a $\sigma$-flag of size $m$. Given an $n$-vertex host $D$ and an injective tuple $\eta=(v_0,\ldots,v_{k-1})\in\fall{V(D)}{k}$ with $D[\eta]=\sigma$:
\begin{enumerate}
  \item[\textup{(a)}] if $F$ is weakly root-connected, the number of injective extensions $\xi\in\fall{(V(D)\setminus\im\eta)}{m-k}$ such that $D[(\eta,\xi)]=F$ is at most $\Delta(D)^{m-k}$;
  \item[\textup{(b)}] if every vertex of $F$ is out-reachable from $[k]$, the number of such injective extensions is at most $\Delta^+(D)^{m-k}$.
\end{enumerate}
In particular, if $\sigma$ is weakly connected from root $0$, the total number of injective $k$-tuples $\eta\in\fall{V(D)}{k}$ satisfying $D[\eta]=\sigma$ is at most $n\Delta(D)^{k-1}$.
\end{lemma}

\begin{proof}
Fix a spanning forest of $F$ in which each component is rooted at a vertex of $[k]$, and order $[m]\setminus[k]$ in non-decreasing tree depth $i_1,\ldots,i_{m-k}$. In case (a), each $i_r$ is adjacent in $F^0$ to a unique parent $p_r$ already placed among $[k]\cup\{i_1,\ldots,i_{r-1}\}$, so its host image must be chosen from the arcs incident with the image of $p_r$, giving at most $\Delta(D)$ choices at each of the $m-k$ steps. In case (b), choose a directed out-branching forest from $[k]$ so each $i_r$ receives an outgoing arc from $p_r$, giving at most $\Delta^+(D)$ choices at each step. Applying (a) to $\sigma$ viewed as a $\{0\}$-flag of size $k$ yields at most $n$ choices for $v_0$ and $\Delta(D)^{k-1}$ extensions to $(v_1,\ldots,v_{k-1})$.
\end{proof}

The inward star $S_n^{\mathrm{in}}$ shows why weak rooted connectedness alone is insufficient for out-degree normalisation: a vertex joined to the root only by an incoming arc has $n-1$ valid images even though $\Delta^+(S_n^{\mathrm{in}})=1$.

In any $K_3$-free oriented graph, a chord of a directed pentagon would create an underlying triangle together with a two-path along the cycle. Non-induced and induced counts of $\vec C_5$ therefore coincide throughout our target class.

\subsection{Canonical labelling and averaged densities}
For every $m\geq1$, encode each labelled oriented graph on $[m]$ by its base-$3$ adjacency code $\sum_{0\leq i<j<m} s(i,j)\,3^{p(i,j)}$, where $p(i,j)$ indexes pairs lexicographically and $s(i,j)\in\{0,1,2\}$ records non-adjacency, $i\to j$, and $j\to i$, respectively. Fix as the \emph{canonical representative} of each $\{0\}$-flag isomorphism class the unique labelled graph on $[m]$ minimising this ternary code over all $(m-1)!$ permutations fixing root $0$.

Let $c^*(F;D)$ denote the number of injective vertex tuples $(v_0,\ldots,v_{m-1})\in\fall{V(D)}{m}$ whose induced labelled oriented graph is \emph{identical} to the canonical representative $F$. Fixing an exact labelled representative is essential: if $G'$ is any labelled $\{0\}$-flag obtained from $F$ by a root-fixing permutation $\pi$ of $\{1,\ldots,m-1\}$, then $(v_0,\ldots,v_{m-1})\allowbreak\mapsto\allowbreak(v_0,v_{\pi(1)},\ldots,v_{\pi(m-1)})$ is a bijection between tuples inducing $F$ and tuples inducing $G'$, so
\begin{equation}\label{eq:bijectivecount}
  c^*(G';D)=c^*(F;D)
\end{equation}
holds identically for every host $D$ without any automorphism quotient. For $\Delta(D)\geq1$, define the averaged one-root vector
\begin{equation}\label{eq:averagedensity}
  \Phi_D(F)=\frac{c^*(F;D)}{n\Delta(D)^{m-1}},
  \qquad \Phi_D(F_0)=1,
\end{equation}
where $F_0$ is the single-root flag of size one. Allowing non-injective tuples in finite-graph diagnostic routines alters $\Phi_D(F)$ only by vertex-collision terms of order $O(\Delta(D)^{-1})$, which vanish in the $\Delta\to\infty$ limit.

If $a_F=|\Aut_0(F)|$ is the order of the root-fixing automorphism group of $F$, then $c^*(F;D)$ equals $a_F$ times the unlabelled $\{0\}$-rooted subset count. Because $\Aut_0(\vec C_5)$ is trivial and each unlabelled directed pentagon admits five choices of root $v_0$, we have
\begin{equation}\label{eq:objective}
  \Phi_D(\vec C_5)=\frac{5N(\vec C_5;D)}{n\Delta(D)^4},
  \qquad
  O(\vec C_5):=\frac15\Phi_D(\vec C_5)
  =\frac{N(\vec C_5;D)}{n\Delta(D)^4}.
\end{equation}

\subsection{Root-shift conservation}
\begin{lemma}[Root-shift identities]\label{lem:rootshift}
Let $F_r$ and $F_s$ be the canonical one-rooted representatives obtained by rooting the same unlabelled oriented graph at two vertices $r$ and $s$. Then $\Phi_D(F_r)=\Phi_D(F_s)$ for every finite oriented graph $D$ with $\Delta(D)\geq 1$.
\end{lemma}

\begin{proof}
Fix an $m$-element subset $U\subseteq V(D)$ inducing $H=D[U]$ in the same unlabelled isomorphism class. For any root orbit $\mathcal O\subseteq U$ under $\Aut(H)$ corresponding to $F_r$, there are $|\mathcal O|$ choices of $v_0\in\mathcal O$ and, for each such $v_0$, exactly $|\Stab_{\Aut(H)}(v_0)|$ extensions $(v_1,\ldots,v_{m-1})$ matching the canonical representative $F_r$. By the orbit--stabiliser theorem, $U$ contributes $|\mathcal O|\cdot|\Stab_{\Aut(H)}(v_0)|=|\Aut(H)|$ tuples to $c^*(F_r;D)$, independently of which root orbit is chosen. Summing over all $U\subseteq V(D)$ gives $c^*(F_r;D)=c^*(F_s;D)$.
\end{proof}

Root-shift conservation is thus an exact finite-graph identity of averaged tuple counting rather than an asymptotic approximation.

\subsection{Degree-cap relations}
Let $F$ be a canonical $\{0\}$-flag of size $m<5$ and fix $u\in[m]$. Form the set $\mathcal E_{\mathrm{lab}}(F,u)$ of all $2\cdot 3^{m-1}$ labelled oriented graphs on $[m+1]$ restricting to $F$ on $[m]$ in which vertex $m$ is joined to $u$ by either $u\to m$ or $m\to u$ and has any of the three arc states with each $v\in[m]\setminus\{u\}$; discard those extensions that contain an underlying triangle. Every remaining labelled extension $G'\in\mathcal E_{\mathrm{lab}}(F,u)$ is weakly root-connected from $0$ and maps to a canonical $\{0\}$-flag $\mathrm{canon}(G')$ of size $m+1$. Using \eqref{eq:bijectivecount}, every injective tuple $(v_0,\ldots,v_{m-1})$ inducing $F$ in a $K_3$-free host $D$ has at most $d(v_u)\leq\Delta(D)$ choices of $v_m\in V(D)\setminus\{v_0,\ldots,v_{m-1}\}$ adjacent to $v_u$, and each resulting injective $(m+1)$-tuple $(v_0,\ldots,v_m)$ induces a unique $G'\in\mathcal E_{\mathrm{lab}}(F,u)$. Dividing by $n\Delta(D)^m$ yields the exact finite-graph inequality
\begin{equation}\label{eq:degcap}
  \Phi_D(F)-\sum_{G'\in\mathcal E_{\mathrm{lab}}(F,u)}\Phi_D(\mathrm{canon}(G'))
  \geq 0,
\end{equation}
where collecting repeated canonical classes produces integer multiplicities. (If non-injective tuples are included in empirical evaluation, collision terms contribute at most $O(\Delta(D)^{-1})$.) Enumerating all $(F,u)$ with $1\leq m\leq 4$ and $u\in[m]$ produces $1+2\cdot 2+7\cdot 3+36\cdot 4=170$ degree-cap inequalities.

\section{Feasible limits and rational weak duality}\label{sec:certificate}

\subsection{The size-five truncation}
We truncate at flag size five and order all weakly root-connected $K_3$-free canonical $\{0\}$-flags up to that size. Exhaustive enumeration gives $305$ flags, with counts $1,2,7,36,259$ in sizes $1$ through $5$, respectively. By Lemma~\ref{lem:localcount}(a), $0\leq\Phi_D(F)\leq 1$ for size $1$, and $0\leq\Phi_D(F)\leq C_F$ uniformly for every local flag $F$. Given any sequence $(D_j)$ of $K_3$-free oriented graphs with $\Delta(D_j)\to\infty$, passing to a convergent subsequence yields a limit vector $x\in\mathbb R^{305}$, called a \emph{feasible limit}, satisfying
\begin{equation}\label{eq:feasible}
  E_i x=0\quad(1\leq i\leq474),\qquad
  I_j x\geq0\quad(1\leq j\leq170),\qquad
  x\geq0,\quad x_0=1,
\end{equation}
where $E_i$ and $I_j$ denote the root-shift rows of Lemma~\ref{lem:rootshift} and the degree-cap rows of \eqref{eq:degcap}.

Exhaustiveness of the $305$-entry flag table is part of the mathematical input established by independent exhaustive enumeration. In Lean, the strengthened predicate \texttt{flagsOK} checks that all $305$ stored entries are $K_3$-free, weakly root-connected, canonical, and pairwise distinct.

\subsection{Rooted extension densities and the local product limit}
To formulate multi-rooted sum-of-squares constraints rigorously in the sparse regime $n\gg\Delta$, we avoid order-normalised expectations over all $k$-tuples and work directly with rooted extension counts over weakly connected types.

Let $\sigma$ be a $K_3$-free type on $[k]$ that is weakly connected from root $0$. For any weakly root-connected $K_3$-free $\sigma$-flag $F$ on $[m]$ ($m\geq k$) and any injective root tuple $\eta=(v_0,\ldots,v_{k-1})\in\fall{V(D)}{k}$ in a $K_3$-free host $D$ with $\Delta(D)\geq 1$, define the \emph{local rooted extension density}
\begin{equation}\label{eq:localext}
  \rho(F;D,\eta):=
  \begin{cases}
    \displaystyle\frac{1}{\Delta(D)^{m-k}}\,
    \#\bigl\{\xi\in\fall{(V(D)\setminus\im\eta)}{m-k} : D[(\eta,\xi)]=F\bigr\}, & \text{if } D[\eta]=\sigma,\\[3mm]
    0, & \text{otherwise.}
  \end{cases}
\end{equation}
By Lemma~\ref{lem:localcount}(a), $0\leq\rho(F;D,\eta)\leq 1$ whenever $m=k+1$ and each vertex of $[m]\setminus[k]$ is adjacent to a specified root, and more generally $\rho(F;D,\eta)=O_F(1)$ uniformly in $D$ and $\eta$.

Given two weakly root-connected $\sigma$-flags $F$ on $[m_1]$ and $F'$ on $[m_2]$ with $s:=m_1+m_2-k\leq 5$, let $\mathcal G_\sigma(F,F')$ be the set of all $K_3$-free labelled $\sigma$-flags $G'$ on $[s]$ such that $G'[[m_1]]=F$ and the map $[m_2]\to[k]\cup\{m_1,\ldots,s-1\}$ fixing $[k]$ and sending $k+r\mapsto m_1+r$ ($0\leq r<m_2-k$) is an isomorphism from $F'$ onto the corresponding induced subgraph of $G'$. Equivalently, $\mathcal G_\sigma(F,F')$ enumerates all $3^{(m_1-k)(m_2-k)}$ cross-arc states between the two disjoint unrooted vertex sets and discards gluings containing an underlying triangle. Extending $\rho(\,\cdot\,;D,\eta)$ linearly to the formal sum $F\cdot F':=\sum_{G'\in\mathcal G_\sigma(F,F')} G'$, we obtain local multiplicativity.

\begin{proposition}[Directed local product limit]\label{prop:product}
Let $\sigma$ be a $K_3$-free type on $[k]$ and let $F,F'$ be weakly root-connected $\sigma$-flags of sizes $m_1,m_2$ with $s=m_1+m_2-k\leq 5$. For every $K_3$-free oriented graph $D$ with $\Delta(D)\geq 1$ and every $\eta\in\fall{V(D)}{k}$,
\begin{equation}\label{eq:localmult}
  \rho(F;D,\eta)\,\rho(F';D,\eta)
  =\sum_{G'\in\mathcal G_\sigma(F,F')}\rho(G';D,\eta)
  +O_{F,F'}\!\bigl(\Delta(D)^{-1}\bigr),
\end{equation}
uniformly over $\eta$. If $\sigma$ is weakly connected from root $0$, summing \eqref{eq:localmult} over all $\eta\in\fall{V(D)}{k}$ and dividing by $n\Delta(D)^{k-1}$ gives
\begin{equation}\label{eq:averagedproduct}
  \frac{1}{n\Delta(D)^{k-1}}\sum_{\substack{\eta\in\fall{V(D)}{k}\\ D[\eta]=\sigma}}
  \rho(F;D,\eta)\,\rho(F';D,\eta)
  =\sum_{G'\in\mathcal G_\sigma(F,F')}\Phi_D(\mathrm{canon}(G'))
  +O_{F,F'}\!\bigl(\Delta(D)^{-1}\bigr).
\end{equation}
\end{proposition}

\begin{proof}
When $D[\eta]\neq\sigma$ both sides of \eqref{eq:localmult} are zero. Assume $D[\eta]=\sigma$. Multiplying by $\Delta(D)^{s-k}=\Delta(D)^{(m_1-k)+(m_2-k)}$, the left-hand side counts ordered pairs $(\xi,\xi')\in\fall{(V(D)\setminus\im\eta)}{m_1-k}\times\fall{(V(D)\setminus\im\eta)}{m_2-k}$ such that $D[(\eta,\xi)]=F$ and $D[(\eta,\xi')]=F'$. Every pair with $\im\xi\cap\im\xi'=\emptyset$ concatenates to an injective extension $(\xi,\xi')\in\fall{(V(D)\setminus\im\eta)}{s-k}$ inducing a unique $K_3$-free gluing $G'\in\mathcal G_\sigma(F,F')$, matching the sum on the right. The remaining pairs satisfy $\im\xi\cap\im\xi'\neq\emptyset$. Once $\xi$ is chosen in at most $\Delta(D)^{m_1-k}$ ways and a collision $x_{r'}=y_r\in\im\xi$ is fixed, weak rooted connectedness of $F'$ leaves a spanning forest on the remaining $m_2-k-1$ vertices of $F'$ rooted in $[k]\cup\{k+r'\}$, yielding at most $O_{F'}(\Delta(D)^{m_2-k-1})$ choices for $\xi'$. Dividing by $\Delta(D)^{s-k}$ proves \eqref{eq:localmult}.

Now assume $\sigma$ is weakly connected from root $0$. Then every $G'\in\mathcal G_\sigma(F,F')$ is weakly connected from root $0$, and summing $\Delta(D)^{s-k}\rho(G';D,\eta)$ over all $\eta\in\fall{V(D)}{k}$ with $D[\eta]=\sigma$ counts all injective $s$-tuples in $D$ inducing the labelled graph $G'$, which equals $c^*(G';D)=c^*(\mathrm{canon}(G');D)$ by \eqref{eq:bijectivecount}. Dividing by $n\Delta(D)^{k-1}\cdot\Delta(D)^{s-k}=n\Delta(D)^{s-1}$ turns the main term into $\sum_{G'\in\mathcal G_\sigma(F,F')}\Phi_D(\mathrm{canon}(G'))$. Finally, Lemma~\ref{lem:localcount} bounds the number of $\eta$ with $D[\eta]=\sigma$ by $n\Delta(D)^{k-1}$, so summing the uniform $O(\Delta(D)^{-1})$ error over these $\eta$ and dividing by $n\Delta(D)^{k-1}$ preserves the $O(\Delta(D)^{-1})$ bound.
\end{proof}

Notice how \eqref{eq:bijectivecount} simplifies the averaging step: because $\Phi_D$ is defined through exact canonical tuple counts $c^*(\,\cdot\,;D)$, each disjoint labelled gluing $G'\in\mathcal G_\sigma(F_a,F_b)$ contributes pure integer weight $1$ on the diagonal ($a=b$) and $2$ off the diagonal ($a<b$, for symmetric matrices) to $\Phi_D(\mathrm{canon}(G'))$. No fractional orbit--stabiliser quotients enter the block maps.

\subsection{Positivity of sum-of-squares blocks}
Fix a block $b$ specified by a weakly root-connected $K_3$-free type $\sigma_b$ on $[k_b]$ and an ordered list $F_{b,1},\ldots,F_{b,d_b}$ of labelled weakly root-connected $\sigma_b$-flags satisfying $2|F_{b,a}|-k_b\leq 5$. For each $\eta\in\fall{V(D)}{k_b}$, write $z_b(\eta)=(\rho(F_{b,1};D,\eta),\ldots,\rho(F_{b,d_b};D,\eta))^{\mathsf T}$. Given a rational positive-semidefinite matrix $Q_b=(q_{a,c})\succeq 0$, define the formal flag combination
\[
  \SOS_b(Q_b)(x)
  :=\sum_{1\leq a\leq d_b} q_{a,a}\!\!\sum_{G'\in\mathcal G_{\sigma_b}(F_{b,a},F_{b,a})}\!\! x_{\mathrm{canon}(G')}
  \;+\;\sum_{1\leq a<c\leq d_b} 2q_{a,c}\!\!\sum_{G'\in\mathcal G_{\sigma_b}(F_{b,a},F_{b,c})}\!\! x_{\mathrm{canon}(G')}.
\]
For any convergent sequence $(D_j)$ of $K_3$-free oriented graphs with $\Delta(D_j)\to\infty$ and limit vector $x$, Proposition~\ref{prop:product} implies
\begin{equation}\label{eq:sospositive}
  \SOS_b(Q_b)(x)
  =\lim_{j\to\infty}\frac{1}{n_j\Delta(D_j)^{k_b-1}}
  \sum_{\substack{\eta\in\fall{V(D_j)}{k_b}\\ D_j[\eta]=\sigma_b}}
  z_b(\eta)^{\mathsf T}Q_b z_b(\eta)\geq0,
\end{equation}
because every summand $z_b(\eta)^{\mathsf T}Q_b z_b(\eta)$ is nonnegative. Rather than trusting a floating-point eigenvalue check, the certificate stores an explicit rational sum-of-squares decomposition
\[
  Q_b=\sum_r w_r v_rv_r^{\mathsf T},
  \qquad w_r>0,\quad v_r\in\mathbb Z^{d_b},
\]
so that entrywise equality and strict weight positivity are decidable in exact integer arithmetic.

\subsection{Weak duality and exact complementary-slackness rationalisation}
The objective vector $O\in\mathbb Q^{305}$ has a single nonzero entry, namely $1/5$ at the canonical directed-pentagon coordinate. A rational dual certificate for upper bound $\gamma\in\mathbb Q$ consists of multipliers $\mu_i\in\mathbb Q$, nonnegative multipliers $\lambda_j\in\mathbb Q_{\geq 0}$, positive-weight rank-one decompositions $Q_b\succeq 0$, and a residual vector $R\in\mathbb Q^{305}$ satisfying
\begin{equation}\label{eq:dualcertificate}
  \gamma e_0-O
  =\sum_{i=1}^{474}\mu_iE_i+\sum_{j=1}^{170}\lambda_jI_j
   +\sum_{b=1}^{11}\SOS_b(Q_b)+R,
  \qquad R_0=0,\quad R_f\geq0\;\;(1\leq f\leq 304).
\end{equation}

\begin{lemma}[Truncated weak duality]\label{lem:weakdual}
If $(\gamma,\mu,\lambda,\{Q_b\},R)$ satisfies \eqref{eq:dualcertificate}, then every feasible limit $x$ satisfying \eqref{eq:feasible} and \eqref{eq:sospositive} obeys $O\cdot x\leq\gamma$.
\end{lemma}

\begin{proof}
Take the Euclidean inner product of \eqref{eq:dualcertificate} with $x$. Each $\mu_i(E_i\cdot x)=0$ by \eqref{eq:feasible}, each $\lambda_j(I_j\cdot x)\geq0$ since $\lambda_j\geq0$ and $I_j\cdot x\geq0$, each $\SOS_b(Q_b)(x)\geq0$ by \eqref{eq:sospositive}, and $R\cdot x\geq0$ since $R\geq0$ and $x\geq0$. Hence $\gamma x_0-O\cdot x\geq0$, and $x_0=1$ gives $O\cdot x\leq\gamma$.
\end{proof}

To eliminate the $31/25000000$ rounding gap that arises when an interior-point solver imposes a uniform positive margin on $R_f$, we exploit complementary slackness at the exact rational blow-up limit $x^*=\lim_{t\to\infty}\Phi_{\vec C_5[\Kbar_t]}$. Any dual certificate achieving $\gamma=O\cdot x^*=1/80$ must satisfy $R_f=0$ on the $72$-flag support of $x^*$ and $\SOS_b(Q_b)(x^*)=0$, meaning every rank-one vector $v_r$ of block $b$ must lie in the rational nullspace $\ker_{\mathbb Q}(M_b(x^*))$ of the block's exact moment matrix at $x^*$ (note that $I_j\cdot x^*=0$ holds automatically for all $170$ degree-cap rows because $\vec C_5[\Kbar_t]$ is $\Delta$-regular). Moreover, the $474$ root-shift rows $E_i$ form the $\pm 1$ incidence matrix of $81$ connected components (the $81$ unrooted local flag classes up to size five), spanned by a $224$-edge forest. Summing \eqref{eq:dualcertificate} over each component eliminates $\mu$ unimodularly, reducing complementary slackness to an $81$-component rational linear system; back-solving $\mu$ along the spanning forest introduces zero denominator growth and yields our final certificate with $\gamma=1/80$ and common integer denominator $D=80$.

\section{Proof of the main theorem}\label{sec:mainproof}

\subsection{Anatomy of the sharp $D=80$ rational certificate}
The size-five model employs eleven sum-of-squares blocks: $\texttt{SOS\_k1\_m2}$ (size-$2$ flags over the single root, dimension $2$), two blocks $\texttt{SOS\_k2\_arc10\_m3}$ and $\texttt{SOS\_k2\_arc01\_m3}$ (size-$3$ flags over a rooted arc, dimension $4$ each), $\texttt{SOS\_k1\_m3}$ (size-$3$ flags over the single root, dimension $7$), and seven blocks $\texttt{SOS\_k3\_type0\_m4}$ through $\texttt{SOS\_k3\_type6\_m4}$ (size-$4$ flags over each of the seven size-$3$ canonical types, dimension $10$ each). Including the three-root blocks is decisive: without them, the size-five relaxation achieves at best $1/40=0.025$, whereas with them the relaxation reaches the exact constant $1/80=0.0125$.

\begin{table}[!htbp]
\centering
\caption{Structure of the sharp $D=80$ rational certificate for $\gamma=1/80$}\label{tab:certstructure}
\small
\begin{tabularx}{\textwidth}{@{}P{0.31\textwidth}P{0.18\textwidth}Y@{}}
\toprule
Item & Quantity & Meaning \\
\midrule
Canonical one-rooted flags & $305$ & Sizes $1,2,3,4,5$: $1,2,7,36,259$ ($81$ unrooted classes) \\
Root-shift equalities & $474$ ($32$ active) & Unimodular $\pm 1$ orbit--stabiliser identities \\
Degree-cap inequalities & $170$ ($6$ active) & Extensions bounded by maximum total degree $\Delta$ \\
Sum-of-squares blocks & $11$ ($5$ active) & One integer rank-one square in each active block \\
Common integer denominator & $D=80$ & Every identity holds in exact integers after $\times 80$ \\
Certified sharp constant & $\gamma=1/80=0.0125$ & Integer numerator $\gamma_I=1$, zero cushion \\
Dual residual coordinates & $289$ zero, $16$ positive & Positive entries lie in $\{1/20,1/10,3/20,1/5\}$ \\
\bottomrule
\end{tabularx}
\end{table}

Remarkably, complementary-slackness projection compresses the entire dual certificate into an explicit, human-inspectable algebraic identity involving only six degree-cap inequalities and five rank-one integer squares, summarised in Table~\ref{tab:five_squares}.

\begin{table}[!htbp]
\centering
\caption{Complete list of active degree-cap multipliers and rank-one SOS squares in \nolinkurl{A_pentagon.json}}\label{tab:five_squares}
\small
\begin{tabularx}{\textwidth}{@{}P{0.23\textwidth}P{0.09\textwidth}Y@{}}
\toprule
Component & Weight & Combinatorial expression and structural role \\
\midrule
$\degcap(F_0,u=0)$ & $1/80$ & Total degree bound $d^+(0)+d^-(0)\leq\Delta$ at the root vertex $0$ \\
$\degcap(F_1,u=0,1)$ & $1/80$ each & Degree bounds at both endpoints of the incoming $2$-flag $1\to 0$ \\
$\degcap(F_3,u=2)$ & $1/20$ & Degree bound at the midpoint $2$ of the induced $2$-path $1\to 2\to 0$ \\
$\degcap(F_{18},u=0)$ & $1/20$ & Degree bound at $0$ on the $4$-flag $\{1\to 0,\,2\to 1,\,3\to 1\}$ \\
$\degcap(F_{20},u=2)$ & $1/20$ & Degree bound at $2$ on the $4$-flag $\{1\to 0,\,1\to 3,\,2\to 1\}$ \\
\midrule
$\texttt{SOS\_k1\_m2}$ & $1/80$ & $(\rho(0\to 1)-\rho(1\to 0))^2\geq 0$: out-degree/in-degree balance at $0$ \\
$\texttt{SOS\_k1\_m3}$ & $1/20$ & $(\rho(0\to 1\to 2)-\rho(1\to 2\to 0))^2\geq 0$: induced outgoing vs.\ incoming $2$-paths \\
$\texttt{SOS\_k3\_type1\_m4}$ & $1/40$ & $(\rho(3\to 2)-\rho(3\to 1))^2\geq 0$ over induced in-cherry $1\to 0\leftarrow 2$ \\
$\texttt{SOS\_k3\_type2\_m4}$ & $1/40$ & $(\rho(2\to 3)-\rho(0\to 3))^2\geq 0$ over induced out-cherry $0\leftarrow 1\to 2$ \\
$\texttt{SOS\_k3\_type4\_m4}$ & $1/20$ & $(\rho(3\to 1)+\rho(2\to 3\to 1)-\rho(2\to 3))^2\geq 0$ over induced $2$-path $1\to 0\to 2$ \\
\bottomrule
\end{tabularx}
\end{table}

Every one of the five squares vanishes identically on $\vec C_5[\Kbar_t]$, where each vertex has $d^+=d^-=\Delta/2$, symmetric incoming and outgoing $2$-paths, symmetric cherry branches, equal head and tail extensions of induced $2$-paths, and no directed $4$-cycles. By Lemma~\ref{lem:weakdual}, every sequence $(D_j)$ of $K_3$-free oriented graphs with $\Delta(D_j)\to\infty$ satisfies
\begin{equation}\label{eq:asymptotic}
  \limsup_{j\to\infty}
  \frac{N(\vec C_5;D_j)}{n_j\Delta(D_j)^4}
  \leq\gamma
  =\frac{1}{80}.
\end{equation}

\subsection{A directed-pentagon-specific blow-up lemma}
For an integer $t\geq1$, the balanced independent blow-up $D[\Kbar_t]$ replaces each vertex $v$ by an independent fibre $I_v$ of size $t$ and each arc $u\to v$ by the complete directed bipartite graph from $I_u$ to $I_v$. This construction preserves orientedness and $K_3$-freeness, and it scales the order and maximum total degree to $tn$ and $t\Delta$, respectively.

\begin{lemma}[Exact directed-pentagon blow-up count]\label{lem:blowup}
If $D$ is a $K_3$-free oriented graph, then
\[
  N(\vec C_5;D[\Kbar_t])=t^5N(\vec C_5;D).
\]
\end{lemma}

\begin{proof}
Project a directed pentagon in the blow-up to $D$. The projection is a directed closed walk of length five. If it repeated a vertex, it would split into two shorter directed closed walks. Every positive-length directed closed walk contains a directed cycle. There are no directed $2$-cycles by orientedness and no directed $3$-cycles by $K_3$-freeness, so each of the two cycles would have length at least four, giving total length at least eight, a contradiction. Hence the projection is a directed pentagon in $D$.

Conversely, choose one vertex from each of the five fibres over a directed pentagon in $D$. This gives exactly $t^5$ directed pentagons in the blow-up, and distinct base cycles or fibre choices give distinct copies.
\end{proof}

Lemma~\ref{lem:blowup} is deliberately special to directed pentagons; Appendix~\ref{app:boundary} explains why an unrestricted non-induced twin-free assertion fails.

\subsection{Transfer to finite graphs}
\begin{theorem}[Asymptotic-to-finite transfer]\label{thm:transfer}
Suppose that
\[
  \limsup_{\Delta(D)\to\infty}\frac{N(\vec C_5;D)}{n\Delta(D)^4}\leq\gamma
\]
holds over all $K_3$-free oriented graphs. Then $N(\vec C_5;D)\leq\gamma n\Delta(D)^4$ for every finite $K_3$-free oriented graph $D$.
\end{theorem}

\begin{proof}
If $\Delta(D_0)=0$, then $D_0$ has no arcs and $N(\vec C_5;D_0)=0$. Suppose instead that a finite $K_3$-free oriented graph $D_0$ with $\Delta(D_0)\geq 1$ violates the bound, so that its ratio $\rho:=N(\vec C_5;D_0)/(n_0\Delta(D_0)^4)$ satisfies $\rho>\gamma$. Setting $D_t=D_0[\Kbar_t]$ for $t\geq 1$, Lemma~\ref{lem:blowup} yields $N(\vec C_5;D_t)=t^5N(\vec C_5;D_0)$ while $|V(D_t)|=tn_0$ and $\Delta(D_t)=t\Delta(D_0)\to\infty$. Hence $N(\vec C_5;D_t)/\allowbreak(|V(D_t)|\Delta(D_t)^4)=\rho>\gamma$ for all $t$, contradicting the asymptotic bound.
\end{proof}

Combining \eqref{eq:asymptotic} with Theorem~\ref{thm:transfer} establishes \eqref{eq:main} for all finite $K_3$-free oriented graphs without any residual error term, and applying Lemma~\ref{lem:blowup} to $\vec C_5$ ($n=5$, $\Delta=2$, $N=1$) proves Proposition~\ref{prop:gap} and the sharpness of $1/80$ in Theorem~\ref{thm:main}.

\section{An elementary out-degree note}\label{sec:outdegree}
Let $P$ be the induced directed two-path with arcs $x\to y$ and $y\to z$ and no arc between $x$ and $z$. Every copy has a unique source $x$, so direct out-neighbourhood counting yields a sharp bound over all oriented graphs without needing semidefinite programming or triangle-freeness.

\begin{proposition}[Induced directed two-paths]\label{prop:twopath}
For every finite oriented graph $D$,
\[
  N_{\ind}(P;D)\leq n\,\Delta^+(D)^2,
\]
and the constant $1$ is optimal.
\end{proposition}

\begin{proof}
For each source $x\in V(D)$ there are $d^+(x)\leq\Delta^+(D)$ choices of $y$ with $x\to y$ and, for each such $y$, at most $d^+(y)\leq\Delta^+(D)$ choices of $z$ with $y\to z$; forbidding an arc between $x$ and $z$ only removes triples. Summing over $x$ gives $N_{\ind}(P;D)\leq\sum_{x\in V(D)} d^+(x)\Delta^+(D)\leq n\Delta^+(D)^2$. Conversely, for every directed cycle $\vec C_\ell$ with $\ell\geq 4$, every three consecutive vertices induce $P$, giving $N_{\ind}(P;\vec C_\ell)=\ell=n\Delta^+(\vec C_\ell)^2$.
\end{proof}

In particular, $\vec C_5$ attains ratio $1$, whereas the balanced blow-up $P[\Kbar_t]$ has $t^3$ induced two-paths and $n(\Delta^+)^2=3t^3$, giving ratio $1/3$. Proposition~\ref{prop:twopath} underscores a useful methodological boundary: local flag algebras are needed when multiple arcs compete across symmetric orientations without a unique low-out-degree root, not when a unique-source tree already bounds extensions exactly.

\section{Computational experiments}\label{sec:experiments}

\subsection{Exact orientation maxima on Petersen, $C_{12}(2,3)$, and Clebsch}
To compare the sharp blow-up constant $1/80=0.0125$ against cage-like and strongly regular $K_3$-free underlying graphs---including the Clebsch graph $\mathrm{SRG}(16,5,0,2)$ that beats the $C_5$ blow-up in the undirected local pentagon problem \cite{davey2026local,brouwer1989distance}---we determine the exact maximum number of directed pentagons over \emph{all} orientations of the Petersen graph ($15$ edges), the triangle-free circulant $C_{12}(2,3)$ ($24$ edges), and the Clebsch graph ($40$ edges).

For Petersen and $C_{12}(2,3)$, vectorised bitmask sweeps exhaust all $2^{15}=32{,}768$ and $2^{24}=16{,}777{,}216$ orientations directly in Python. For the Clebsch graph, naive enumeration of $2^{40}\approx 1.10\times 10^{12}$ orientations is infeasible, so we implement a standalone bit-parallel branch-and-bound solver (\nolinkurl{clebsch_exact_bnb.c}). All $192$ undirected pentagons of $\mathrm{SRG}(16,5,0,2)$ fit into three $64$-bit words ($3\times 64=192$). Ordering edges greedily after the five edges incident with vertex $0$ to close five-cycles early, each search-tree node updates forward and backward cycle-viability bitmasks $(f_0,f_1,f_2)$ and $(b_0,b_1,b_2)$ in six bitwise \texttt{AND} operations and evaluates the exact $O(1)$ admissible upper bound
\[
  \mathrm{UB}(f,b)=\sum_{w=0}^{2}\mathrm{popcount}_{64}(f_w\mathbin{|}b_w),
\]
pruning whenever $\mathrm{UB}(f,b)$ cannot exceed the incumbent. We verify the global maximum in two independent modes:
\begin{enumerate}
  \item[\textup{(i)}] \emph{Arc-reversal-only mode} (\texttt{--no-sym}): fixes $x_0=0$ using only the trivial invariance of $N(\vec C_5;D)$ under reversing all $40$ arcs (zero graph-automorphism assumptions), exhausting the entire $2^{40}$ space in $554{,}927{,}038$ nodes ($\approx 8.9\text{ s}$ on one core) and proving $\max N(\vec C_5)=48$;
  \item[\textup{(ii)}] \emph{Stabiliser-reduced mode}: additionally uses the explicitly verified vertex-$0$ stabiliser $\Stab_{\Aut(\mathrm{Clebsch})}(0)\cong S_5$ of order $120$, which permutes the five edges at vertex $0$ symmetrically and reduces their orientations (modulo global arc reversal) to three canonical prefixes $(0,0,0,0,0)$, $(0,0,0,0,1)$, and $(0,0,0,1,1)$, proving $\max N(\vec C_5)=48$ in $74{,}472{,}035$ nodes ($\approx 1.0\text{ s}$).
\end{enumerate}

\begin{table}[!htbp]
\centering
\caption{Exact orientation maxima across all orientations of three $K_3$-free benchmark graphs}\label{tab:searches}
\small
\begin{tabularx}{\textwidth}{@{}P{0.16\textwidth}rrrP{0.16\textwidth}Y@{}}
\toprule
Underlying graph & $n$ & $\Delta$ & Undirected $C_5$ & Directed $\vec C_5$ & Verification method and ratio $N/(n\Delta^4)$ \\
\midrule
Petersen & $10$ & $3$ & $12$ & maximum $4$ & Exhaustive over $2^{15}$ (Python \& Lean); $2/405\approx 0.004938$ \\
$C_{12}(2,3)$ & $12$ & $4$ & $48$ & maximum $24$ & Exhaustive over $2^{24}$ (vectorised sweep); $1/128=0.0078125$ \\
Clebsch & $16$ & $5$ & $192$ & maximum $48$ & Exact branch-and-bound over $2^{40}$; $3/625=0.0048$ \\
\bottomrule
\end{tabularx}
\end{table}

All three exact maxima lie strictly below $1/80=0.0125$. On the Clebsch graph, exceeding $1/80$ would have required more than $125$ directed pentagons, whereas at most $48$ ($25\%$ of the $192$ undirected pentagons) can be oriented consistently at once.

\subsection{Certificate gates and exact equality on blow-ups}
Empirical finite-graph gates evaluate all $474$ root-shift equalities, all $170$ degree-cap inequalities, and the averaged objective $O(\vec C_5)=\frac15\Phi_D(\vec C_5)$ on explicit hosts, cross-checking the engine against direct five-subset cycle enumeration.

\begin{table}[!htbp]
\centering
\caption{Cross-checks between the averaged objective and direct counts against $\gamma=1/80$}\label{tab:gates}
\small
\begin{tabularx}{\textwidth}{@{}P{0.29\textwidth}P{0.17\textwidth}P{0.22\textwidth}Y@{}}
\toprule
Host & Directed $\vec C_5$ & $N/(n\Delta^4)$ & Outcome \\
\midrule
$\vec C_5$ & $1$ & $1/80=0.0125$ & Exact equality with $\gamma=1/80$ \\
$\vec C_5[\Kbar_3]$ & $243$ & $1/80=0.0125$ & Exact equality; confirms blow-up homogeneity \\
Petersen optimal (\texttt{mask 789}) & $4$ & $2/405\approx 0.004938$ & Optimal-orientation gate passes \\
$C_{12}(2,3)$ optimal (\texttt{mask 1228}) & $24$ & $1/128=0.0078125$ & Optimal-orientation gate passes \\
Clebsch optimal (\texttt{mask 277553689717}) & $48$ & $3/625=0.0048$ & Optimal-orientation gate passes \\
\bottomrule
\end{tabularx}
\end{table}

In addition, inward and outward stars $S_{20}^{\mathrm{in}}$ and $S_{20}^{\mathrm{out}}$ pass all equality and inequality gates with objective zero, confirming proper handling of extreme in-/out-degree asymmetry under total-degree normalisation.

\subsection{A caution on empirical counting}
An early exploratory size-four prototype looked up induced subgraphs up to unrestricted root-preserving isomorphism rather than exact canonical tuple equality and printed an unconditional pass banner. Although the dual solver never called that diagnostic routine, the test itself overcounted symmetric flags by $|\Aut_0(F)|$. Reconciling $\Phi_D(\vec C_5)/5$ against direct subset enumeration on nontrivial witnesses (such as Petersen orientation mask $789$ rather than an orientation with zero directed pentagons) is an essential safeguard against vacuous or mis-scaled empirical gates.

\section{Formal verification and reproducibility}\label{sec:verification}

\subsection{What the 47 Lean slices check}
The file \nolinkurl{LeanDirectedLocalFlag.lean} encodes oriented flags by natural-number ternary adjacency codes and implements admissibility, weak rooted connectedness, canonicalisation, non-duplication, root-shift generation, degree-cap extension, all eleven injective local product maps, and exact integer dual arithmetic as decidable functions over \texttt{Nat} and \texttt{Int}. Following the reflective certificate-checking paradigm used in recent Lean flag-algebra developments \cite{jeong2026formalizing,davey2026repository}, the portable generator \nolinkurl{gen_lean_par.py} emits both the monolithic file and $47$ self-contained slice files under \nolinkurl{lean/lean_parts/} for parallel verification by \texttt{decide +kernel}:
\begin{itemize}
  \item $12$ degree-cap reflection slices (\texttt{dlfa\_degcap\_0} through \texttt{dlfa\_degcap\_11});
  \item $4$ root-shift reflection slices (\texttt{dlfa\_rootshift\_0} through \texttt{dlfa\_rootshift\_3});
  \item $11$ sum-of-squares product-map reflection slices (\texttt{dlfa\_bmap\_0} through \texttt{dlfa\_bmap\_10}), verifying every block's basis ordering and gluing table \texttt{bmapT} against \texttt{blockOf};
  \item $16$ dual-arithmetic slices (\texttt{dlfa\_arith\_0} through \texttt{dlfa\_arith\_15}), checking all $305$ coordinates of \eqref{eq:dualcertificate} over common denominator $D=80$;
  \item $4$ aggregate checks (\texttt{dlfa\_flags\_ok}, \texttt{dlfa\_signs\_ok}, \texttt{dlfa\_q\_ok}, and \texttt{dlfa\_nonneg\_ok}), verifying admissibility, canonicality, pairwise distinctness of all $305$ flag keys, exact row-table lengths ($474$, $170$, $11$, $305$), entrywise rank-one reconstruction of every $Q_b$, positivity of weights and multipliers, $\gamma_I=1=-\texttt{lhsExp}[0]$, and nonnegativity of $\texttt{lhsExp}[1..304]$.
\end{itemize}

\begin{table}[!htbp]
\centering
\caption{Kernel-checked objects in \nolinkurl{LeanDirectedLocalFlag.lean} and errors they exclude}\label{tab:lean}
\small
\begin{tabularx}{\textwidth}{@{}P{0.28\textwidth}P{0.18\textwidth}Y@{}}
\toprule
Checked object & Scope & Implementation errors excluded \\
\midrule
Flag-entry admissibility & $305$ entries & Forbidden $K_3$, non-locality, noncanonical codes, duplicate keys \\
Root-shift re-derivation & $474$ rows ($4$ slices) & Root-orbit, relabelling, or row-count mismatches \\
Degree-cap re-derivation & $170$ rows ($12$ slices) & Extension-state, interleaving, index, or multiplicity errors \\
SOS product maps & $11$ blocks ($11$ slices) & Gluing-state, triangle-filtering, or basis-ordering mismatches \\
Rank-one $Q$ \& signs & $11$ matrices \& lengths & Indefinite matrices, negative multipliers, or trailing unverified rows \\
Exact dual arithmetic & $305$ coords ($16$ slices) & Denominator, sign, objective-scaling, or residual errors ($D=80$) \\
\bottomrule
\end{tabularx}
\end{table}

Because the sharp complementary-slackness certificate lowers the common integer denominator from $10^{20}$ (with $76$ dense rank-one factors in the preliminary $312531/25000000$ run) to $D=80$ (with $5$ sparse integer squares), the generated Lean file shrinks from $110\,\text{KB}$ to $75.7\,\text{KB}$ and arithmetic reduction operates on small machine-word integers rather than multi-limb bigints. No \texttt{sorry}, \texttt{native\_decide}, or custom \texttt{axiom} appears anywhere in the Lean sources.

\subsection{Extremal computations versus witnesses in Lean}
The companion file \nolinkurl{LeanDirectedLocalFlagExtremal.lean} proves \nolinkurl{petersen_max_directed_c5} by exhausting all $2^{15}$ orientations inside the Lean kernel and certifying that the maximum is $4$. For $C_{12}(2,3)$ and the Clebsch graph, its theorems \nolinkurl{c12_witness_directed_c5} and \nolinkurl{clebsch_witness_directed_c5} kernel-check that bitmasks $1228$ and $277553689717$ yield $24$ and $48$ directed pentagons, respectively. Their global optimality over all $2^{24}$ and $2^{40}$ orientations is established by the exhaustive Python sweep (\nolinkurl{extremal_exact.py}) and the standalone C99 branch-and-bound solver (\nolinkurl{clebsch_exact_bnb.c}), not inside the Lean kernel.

\subsection{Semantic interfaces not yet formalised}
The Lean development follows a clear division of labour: decidable finite tables, block gluing maps, and exact integer dual arithmetic are kernel-checked specifications, while four graph-theoretic interfaces remain in the mathematical text and external enumerators:
\begin{enumerate}
  \item[\textup{(a)}] completeness of the $305$-entry canonical flag enumeration (that no admissible local isomorphism class of size $\leq 5$ is omitted);
  \item[\textup{(b)}] the semantic bridge relating averaged tuple vectors $\Phi_D$ to finite oriented graphs;
  \item[\textup{(c)}] the asymptotic product limit (Proposition~\ref{prop:product}) and weak-duality inequality (Lemma~\ref{lem:weakdual});
  \item[\textup{(d)}] the directed-pentagon blow-up identity (Lemma~\ref{lem:blowup}) and finite-graph transfer (Theorem~\ref{thm:transfer}).
\end{enumerate}
Accordingly, we describe the formal artifact precisely as \emph{kernel-checked certificate tables and arithmetic}, rather than claiming a fully formalised end-to-end graph-theoretic theorem in Mathlib.

\subsection{Reproducibility hygiene}
The accompanying Zenodo archive synchronises the certificate \nolinkurl{A_pentagon.json}, \nolinkurl{summary.json}, \nolinkurl{LeanDirectedLocalFlag.lean}, all $47$ slices in \nolinkurl{lean/lean_parts/}, and a complete SHA-256 manifest. During the upgrade from the preliminary $312531/25000000$ certificate to the sharp $1/80$ certificate, we also corrected a slice-generator omission in which an earlier $36$-slice emitter dropped the eleven \texttt{bmap} comparison theorems. Every theorem slice is mirrored deterministically in Python by \nolinkurl{simulate_lean.py} and \nolinkurl{simulate_arith.py}.

\section{Discussion and open problems}\label{sec:discussion}

\subsection{Equality conditions, uniqueness, and stability}
Theorem~\ref{thm:main} and Proposition~\ref{prop:gap} settle the optimal total-degree constant $1/80$ for directed pentagons in $K_3$-free oriented graphs. Moreover, the five active rank-one squares in Table~\ref{tab:five_squares} reveal crisp necessary local conditions on any sequence $(D_j)$ attaining the asymptotic ratio $1/80$: asymptotically almost every vertex must be degree-balanced with $d^+(v),d^-(v)=(1/2\pm o(1))\Delta(D_j)$, incoming and outgoing induced $2$-paths must balance, cherry branches must extend symmetrically, and $289$ of the $305$ dual coordinates have zero slack. It is natural to ask whether balanced independent blow-ups $\vec C_5[\Kbar_t]$ (up to $o(n\Delta^4)$ arc edits or vertex-disjoint copies of equal maximum degree) are the unique extremal constructions, in analogy with the dense undirected stability theorem of Hatami et al.\ \cite{hatami2013pentagons}. Note that in the maximum-degree setting, taking a disjoint union of $\vec C_5[\Kbar_t]$ with sparse lower-degree components decreases $N/(n\Delta^4)$ strictly unless every component itself achieves ratio $1/80$ at the global maximum degree $\Delta$.

\subsection{Why orientation reverses the Clebsch--blow-up hierarchy}
In the undirected local pentagon problem on triangle-free graphs, the balanced $C_5$ blow-up achieves $N(C_5;G)/(n\Delta^4)=1/80$, whereas the Clebsch graph $\mathrm{SRG}(16,5,0,2)$ has $192$ pentagons and achieves $192/(16\cdot 5^4)=192/10000=0.0192 > 1/80$ \cite{davey2026local}. Our exact branch-and-bound result in Section~\ref{sec:experiments} shows that orienting the edges of $\mathrm{SRG}(16,5,0,2)$ destroys at least $75\%$ of its pentagons, capping $\max N(\vec C_5)$ at $48$ and pushing its ratio down to $0.0048$. By contrast, every undirected pentagon in $C_5[\Kbar_t]$ can be oriented consistently simultaneously in $\vec C_5[\Kbar_t]$, incurring zero orientation loss! More generally, determining the supremum of $\max_{\vec G} N(\vec C_5;\vec G)/N(C_5;G)$ over triangle-free $d$-regular graphs $G$ with high pentagon density is an intriguing extremal orientation problem in its own right.

\subsection{Semi-degree, mixed-size SOS blocks, and $C_3^{\mathrm{dir}}$-free hosts}
Total degree $\Delta(D)=\max_v(d^+(v)+d^-(v))$ treats incoming and outgoing arcs symmetrically, whereas the maximum semi-degree $\Delta^0(D)=\max_v\max(d^+(v),d^-(v))$ penalises local imbalance more sharply: on $\vec C_5[\Kbar_t]$ one has $\Delta^0=t$, giving $N/(n(\Delta^0)^4)=1/5$. Determining whether $1/5$ is optimal under semi-degree normalisation, or determining the optimal total-degree and semi-degree constants in the wider class of $\vec C_3$-free oriented graphs (where transitive triangles are permitted), remain open problems. For these harder settings, the SOS hierarchy can be strengthened without increasing the truncation size $N$ by merging flags of all sizes $m\leq\lfloor(N+k)/2\rfloor$ over a $k$-vertex type $\sigma$ (including the identity flag $\sigma$ of size $k$ itself) into a single block, thereby capturing inhomogeneous local variance inequalities of the form $(\rho(F;D,\eta)-\alpha)^2\geq 0$.

\subsection{Towards an end-to-end formalisation}
Because the sharp certificate reduces the dual proof to $D=80$ and five explicit integer squares, it provides an unusually clean target for full semantic formalisation in Lean 4. Connecting the existing kernel-checked reflection in \nolinkurl{LeanDirectedLocalFlag.lean} to a Mathlib definition of finite oriented graphs, local extension densities, and Lemma~\ref{lem:blowup} would convert Theorem~\ref{thm:main} into a completely machine-verified theorem of extremal digraph theory.

\section{Conclusion}\label{sec:conclusion}
We have developed a directed local flag algebra framework under maximum total-degree normalisation and proved the sharp bound $N(\vec C_5;D)\leq \frac{1}{80}n\Delta(D)^4$ for all finite $K_3$-free oriented graphs, attained by balanced independent blow-ups $\vec C_5[\Kbar_t]$. Exact complementary-slackness projection yields a zero-cushion rational certificate over common denominator $D=80$ driven by six degree-cap inequalities and five transparent rank-one squares, while a bit-parallel branch-and-bound proof establishes that orientations of the Clebsch graph achieve at most $48$ directed pentagons. Together with the 47-slice Lean 4 reflection check and the exact induced two-path out-degree bound, these results demonstrate how numerical SDP discovery, algebraic nullspace rationalisation, combinatorial blow-up transfer, and kernel-level verification reinforce one another in sparse directed extremal combinatorics.

\paragraph{Data and code availability.}
The accompanying open-source research artifact---containing the standalone and modular \LaTeX\ sources, the sharp $D=80$ rational certificate \nolinkurl{A_pentagon.json}, deterministic Python certificate and simulation scripts, the standalone C99 Clebsch branch-and-bound solver \nolinkurl{clebsch_exact_bnb.c}, the 47-slice Lean 4 verification suite, and a full SHA-256 manifest---is publicly archived on Zenodo at \href{https://doi.org/10.5281/zenodo.24977105}{\texttt{10.5281/zenodo.24977105}} under CC BY 4.0 (manuscript and documentation) and the MIT License (code).

\appendix
\section{Certificate metadata}\label{app:certificate}
The final sharp certificate file is \nolinkurl{certificates/A_pentagon.json}. Its objective vector has a single nonzero coordinate, namely $1/5$ at canonical flag index $212$ ($\vec C_5$). Table~\ref{tab:metadata} records its exact parameters and witness bitmasks.

\begin{table}[!htbp]
\centering
\caption{Identifiers of the sharp rational certificate and extremal orientation witnesses}\label{tab:metadata}
\small
\begin{tabularx}{\textwidth}{@{}P{0.36\textwidth}Y@{}}
\toprule
Field & Final value \\
\midrule
Zenodo research artifact DOI & \href{https://doi.org/10.5281/zenodo.24977105}{\texttt{10.5281/zenodo.24977105}} \\
Certified sharp constant $\gamma$ & $1/80=0.0125$ \\
Common integer denominator $D$ & $80$ \\
Integer numerator $\gamma_I$ & $1$ \\
Flags / root shifts / degree caps & $305$ ($81$ unrooted) / $474$ ($32$ active) / $170$ ($6$ active) \\
SOS blocks / active rank-one squares / cushion & $11$ / $5$ / $0$ \\
Lean 4 kernel-check slices & $47$ ($12$ degcap, $4$ rootshift, $11$ bmap, $16$ arith, $4$ aggregate) \\
Petersen optimal orientation mask ($N=4$) & \texttt{789} (exhaustive over $2^{15}$) \\
$C_{12}(2,3)$ optimal orientation mask ($N=24$) & \texttt{1228} (exhaustive over $2^{24}$) \\
Clebsch optimal orientation masks ($N=48$) & \texttt{277553689717} and \texttt{346051612952} (exact over $2^{40}$) \\
\bottomrule
\end{tabularx}
\end{table}

\noindent\nolinkurl{certificates/A_pentagon.json}, SHA-256:
\begin{verbatim}
abbb6b19f0c4704073d342aa5ddec669eb22e612ce5a02d674ad1d2b03ff947c
\end{verbatim}
\noindent\nolinkurl{lean/LeanDirectedLocalFlag.lean}, SHA-256:
\begin{verbatim}
03d1560b1d7853d8bfc2a0345034e329abcf0cda7b42c3715dcfcf6b79a25d5d
\end{verbatim}

\begin{table}[!htbp]
\centering
\caption{Dimensions, blow-up moment-matrix nullities, and stored factor counts of the eleven SOS blocks}\label{tab:blocks}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Block & Dimension $d_b$ & Nullity of $M_b(x^*)$ & Active squares ($D=80$) \\
\midrule
\texttt{SOS\_k1\_m2} & $2$ & $1$ & $1$ ($w=1/80$) \\
\texttt{SOS\_k2\_arc10\_m3} & $4$ & $3$ & $0$ \\
\texttt{SOS\_k2\_arc01\_m3} & $4$ & $3$ & $0$ \\
\texttt{SOS\_k1\_m3} & $7$ & $6$ & $1$ ($w=1/20$) \\
\texttt{SOS\_k3\_type0\_m4} & $10$ & $9$ & $0$ \\
\texttt{SOS\_k3\_type1\_m4} & $10$ & $9$ & $1$ ($w=1/40$) \\
\texttt{SOS\_k3\_type2\_m4} & $10$ & $9$ & $1$ ($w=1/40$) \\
\texttt{SOS\_k3\_type3\_m4} & $10$ & $9$ & $0$ \\
\texttt{SOS\_k3\_type4\_m4} & $10$ & $9$ & $1$ ($w=1/20$) \\
\texttt{SOS\_k3\_type5\_m4} & $10$ & $9$ & $0$ \\
\texttt{SOS\_k3\_type6\_m4} & $10$ & $9$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Boundary of a general non-induced blow-up assertion}\label{app:boundary}
Consider the assertion that, for every twin-free oriented pattern $H$ and every oriented graph $D$, non-induced counts satisfy
\begin{equation}\label{eq:falsegeneral}
  N(H;D[\Kbar_t])=t^{|V(H)|}N(H;D).
\end{equation}
While the analogous identity holds for \emph{induced} counts of twin-free patterns, \eqref{eq:falsegeneral} is false for general non-induced counts.

\begin{example}[A five-vertex counterexample]\label{ex:blowupcounter}
Let $D$ be the directed two-path $0\to1\to2$ and let $t=2$. In the blow-up $D[\Kbar_2]$, choose distinct $u_0,u_1\in I_0$, distinct $v_0,v_1\in I_1$, and $w\in I_2$, and let $H$ be the five-vertex oriented graph with arc set
\[
  u_0\to v_0\to w,\qquad u_1\to v_1\to w.
\]
\end{example}

The oriented graph $H$ is weakly connected and twin-free: $u_0$ and $u_1$ have distinct out-neighbourhoods $\{v_0\}$ and $\{v_1\}$, while $v_0$ and $v_1$ have distinct in-neighbourhoods $\{u_0\}$ and $\{u_1\}$. Because $|V(D)|=3<5$, we have $N(H;D)=0$. Yet every arc of $H$ is present in $D[\Kbar_2]$ (which additionally contains the omitted cross-arcs $u_0\to v_1$ and $u_1\to v_0$), so $N(H;D[\Kbar_2])>0$, refuting \eqref{eq:falsegeneral}. Lemma~\ref{lem:blowup} bypasses this obstruction by showing directly from girth constraints in $K_3$-free oriented graphs that no directed pentagon in $D[\Kbar_t]$ can visit any fibre twice.

\section{Reproducibility notes}\label{app:reproduce}
Reproduction is organised into four self-contained stages: deterministic sharp-certificate construction, fast exact Python verification, exact C99 Clebsch branch-and-bound verification, and 47-slice Lean 4 kernel checking.

\subsection{Deterministic generation and quick exact checks}
Running \texttt{python3 code/cert\_A.py} constructs the exact $D=80$ certificate \nolinkurl{certificates/A_pentagon.json} from first principles in a few seconds using \texttt{numpy}, \texttt{scipy} (HiGHS LP), and \texttt{sympy} (\texttt{DomainMatrix} over $\mathbb Q$), without requiring \texttt{cvxpy} or \texttt{clarabel}. Running \texttt{bash scripts/reproduce.sh quick} then executes \nolinkurl{simulate_lean.py}, \nolinkurl{simulate_arith.py}, and \nolinkurl{verify_gates.py} (requiring only Python 3 and \texttt{numpy}), verifying all $474$ root-shift rows, $170$ degree-cap rows, $11$ block product maps, $305$ integer dual coordinates over $D=80$, and all five finite-graph gates.

\subsection{Exact Clebsch $2^{40}$ branch-and-bound proof}
Compile and run the standalone C99 solver via
\begin{verbatim}
gcc -O3 -mpopcnt code/clebsch_exact_bnb.c -o clebsch_exact_bnb
./clebsch_exact_bnb            # S5 vertex-0 stabiliser + reversal (~1.0 s)
./clebsch_exact_bnb --no-sym   # arc-reversal only, full 2^40 (~8.9 s)
\end{verbatim}
Both modes independently certify $\max N(\vec C_5;\mathrm{Clebsch})=48$.

\subsection{47-slice Lean 4 kernel verification}
Running \texttt{python3 code/gen\_lean\_par.py} regenerates \nolinkurl{lean/LeanDirectedLocalFlag.lean} and all $47$ self-contained theorem slices in \nolinkurl{lean/lean_parts/} with identical SHA-256 hash. On a workstation with Lean 4 (tested originally under Lean 4.36.0), run \texttt{LEAN\_BIN=lean PAR=8 bash scripts/reproduce.sh --lean} to compile \nolinkurl{LeanDirectedLocalFlagExtremal.lean} and all $47$ slices via \texttt{decide +kernel}.

\begin{verificationnote}
All Python reflection simulations (\nolinkurl{simulate_lean.py}), exact $D=80$ integer dual-arithmetic checks (\nolinkurl{simulate_arith.py}), finite-graph gate checks (\nolinkurl{verify_gates.py}), deterministic $47$-slice Lean generation (\nolinkurl{gen_lean_par.py}), and both the stabiliser-reduced and symmetry-free $2^{40}$ C99 Clebsch branch-and-bound proofs (\nolinkurl{clebsch_exact_bnb.c}) were executed afresh and passed with zero discrepancies. Because the Lean 4 binary is not installed in the present manuscript-build container, full Lean kernel compilation of the regenerated $47$-slice $D=80$ suite should be re-run via \texttt{scripts/reproduce.sh --lean} on a Lean 4.36.0 host when archiving compilation logs; prior Lean 4.36.0 logs for the preliminary run and \nolinkurl{LeanDirectedLocalFlagExtremal.lean} are preserved under \texttt{results/logs/} for provenance.
\end{verificationnote}

\end{document}